\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1.18in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr,graphicx}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.53,0.18,0.095}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={Every Continuum as a Hamilton--Jacobi Limit Set for One Near-Flat Metric},pdfauthor={Akram Younso (project director and contact)}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}

\newcommand{\Cl}{\operatorname{Clust}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\figpdf}[2]{\par\medskip\noindent\hfil\includegraphics[width=#2]{#1}\hfil\par}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\reg}{\mathcal R}
\newcommand{\Aq}{\mathcal A}
\newcommand{\Jq}{\mathcal J}
\newcommand{\Pq}{\mathcal P}
\newcommand{\divv}{\operatorname{div}}
\newcommand{\Ebb}{\mathbb E}
\newcommand{\Pbb}{\mathbb P}

\newcommand{\Z}{\mathbb Z}

\newcommand{\cV}{\mathcal V}

\newcommand{\cZ}{\mathcal Z}

\newcommand{\cd}{c_*}

\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries HAMILTON--JACOBI EQUATIONS \quad / \quad DYNAMICS}
\hfill{\footnotesize\color{muted}31 December 2026}
\par\vspace{10pt}
{\raggedright\noindent\color{ink}\fontsize{22}{25}\selectfont\bfseries
Every Continuum as a Hamilton--Jacobi\\
Limit Set for One Near-Flat Metric\par}
\vspace{7pt}
\noindent{\large\textbf{Akram Younso}}\quad{\small Project director and contact person}\\[2pt]
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\par\vspace{5pt}\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\vspace{6pt}
\noindent\textbf{Abstract.}
On the flat four-torus we construct smooth Hamiltonians with momentum
Hessian $2I$ and divergence-free drift for which the equation
\[
             h u_h + H(q,Du_h)-h\Delta u_h=0
\]
can fail to select a limit even modulo additive constants.
Every nonempty compact connected metrizable space occurs as the set
of uniform subsequential limits, up to homeomorphism.
On the six-torus one smooth Riemannian metric, arbitrarily close
to flat, realizes all these
possibilities as the cohomology class varies on one affine line.
The critical value is a positive definite quadratic form on the
two-plane containing the line. The parameter forms are harmonic, the volume density is constant
and the result holds for the Laplace--Beltrami operator of the
metric itself. The same examples
belong to every Gevrey class of order strictly greater than one.

Another example has a unique minimizing invariant probability,
supported on one periodic orbit. Its viscous critical value divided
by $h$ has exactly $[-(\log 2)/2,0]$ as its cluster set. We derive
an asymptotic formula at every sufficiently small scale by estimating
the cost of returning to a saddle through a quadratic tangency.
The return estimate controls both the nonlinear discounted equation
and a principal eigenvalue.

\par\vspace{11pt}
\noindent{\color{accent}\rule{\linewidth}{0.45pt}}
\figpdf{orbits.pdf}{0.92\linewidth}
\par\smallskip\noindent{\small\textbf{The return in a section.}
The linear step doubles $x$ and halves $y$. The dashed arrow is
one nonlinear step. A shift of $2^{1-m}$ closes the orbit through
$(2^{-m},1)$ after $m$ linear steps and one return, shown for $m=5$.
The curves join samples and do not depict the intervening flow.}
\newpage
\section{Main results}\label{sec:intro}

Let $\T^d=\R^d/\Z^d$. We take $\Delta=\sum_j\partial_j^2$ and let
$\Cl(u_h)$ denote the set of uniform limits along sequences $h\downarrow0$.
A continuum here means a nonempty compact connected metrizable space.
The critical value at a constant closed form $\omega$ is
\[
       \alpha_H(\omega)=\inf_{f\in C^\infty(\T^d)}
                  \max_q H(q,\omega+Df).
\]
We identify covectors with coordinate vectors when using flat coordinates.

\begin{thm}[Constant momentum Hessian]\label{thm:uniform}
For every continuum $K$ there are smooth $b:\T^4\to\R^4$ and
$V:\T^4\to[0,\infty)$ such that
\begin{equation}\label{eq:H}
 H(q,p)=|p|^2-b(q)\cdot p-V(q),\qquad \alpha_H(0)=0,
\end{equation}
and the unique periodic solutions of
\begin{equation}\label{eq:discount}
             h u_h+H(q,Du_h)-h\Delta u_h=0
\end{equation}
satisfy $\Cl(u_h)\simeq K$. One can use the same divergence-free $b$ for all $K$.
There is a point $q_*$ with $u_h(q_*)\to0$, so the conclusion also
holds for $u_h-u_h(q_*)$.
\end{thm}

The earlier examples in \cite{prior} used a kinetic energy whose Hessian could vanish. Here the Hessian is constant and positive definite, and the same drift serves every continuum. Taking $K$ to be an interval answers the general convergence question
in \cite[Remark 4(iv)]{MNT} negatively with a uniformly positive
momentum Hessian. The example uses a drift. The fixed mechanical
problem with $b=0$ has different features. In particular
\cite{MNT} proves convergence at equal discount and viscosity in a
nondegenerate mechanical setting. Results for a finite hyperbolic
Aubry set appear in \cite{ISM}. The regime of a faster vanishing
viscosity is studied in \cite{WZ}. For the pure vanishing-viscosity
problem see also \cite{LTY}.

\begin{thm}[One Riemannian metric]\label{thm:metric}
Arbitrarily close to the standard flat metric in $C^\infty$,
there is a single Riemannian metric $g$ on $\T^6=\T^4\times\T^2$,
with last two coordinates $\xi,\eta$, for which the geodesic
Hamiltonian $G(x,p)=|p|_{g^*}^2$ satisfies
\[
            \alpha_G(a\,d\xi+r\,d\eta)=a^2+r^2
                      \qquad(a,r\in\R).
\]
Its volume density in these coordinates
is one, and $d\xi,d\eta$ are harmonic. For every continuum $K$ there exists $c\in[0,1]$
such that, at $\omega=d\xi+c\,d\eta$, the solutions of
\begin{equation}\label{eq:metric}
       h u_h+G(x,\omega+Du_h)-h\Delta_g u_h=\alpha_G(\omega)
\end{equation}
have $\Cl(u_h)\simeq K$. The same $c$ works for the flat Laplacian.
For either operator all limiting functions vanish at a common point.
The two operators have the same limits along every convergent
subsequence.
\end{thm}

Each cluster set above is obtained with the equation, including the
class, fixed while $h$ tends to zero. The parameter $c$ chooses the
entire family of limits. In a compact family continuous for $h>0$ the
cluster set is always a continuum, by nested intersection of the
closures of the images of $(0,\delta)$. The theorem realizes the
full range allowed by this observation.

\begin{thm}[One minimizing probability]\label{thm:spectral}
There are smooth data \eqref{eq:H} on $\T^4$ with $\operatorname{div} b=0$
for which the only
minimizing invariant probability is supported on one periodic orbit
$\Gamma$. Write $k_h$ for the constant admitting a periodic solution
of
\[
                  H(q,Dv_h)-h\Delta v_h=k_h .
\]
Then, with $\cd=(\log 2)/2$,
\begin{equation}\label{eq:ranges}
    \Cl(k_h/h)=[-\cd,0],\qquad
    \Cl\big(u_h(q)\big)=[0,\cd]\quad(q\in\Gamma)
\end{equation}
for the solution of \eqref{eq:discount}. Thus $k_0=0$ has no
right derivative as a function of viscosity. In this example the
limits of $u_h$ differ only by additive constants.
\end{thm}

\begin{thm}[Regularity]\label{thm:reg}
All coefficients in Theorems~\ref{thm:uniform}--\ref{thm:spectral}
can be chosen to belong simultaneously to all Gevrey classes of
order $s>1$. Thus for every such $s$ each coefficient satisfies
$\|D^r f\|_\infty\le C_s^{r+1}(r!)^s$ for all $r\ge0$.
\end{thm}

In Theorem~\ref{thm:spectral} a zero-cost homoclinic trajectory and
a neutral transverse variable are present. Uniqueness of the minimizing
probability is compatible with both. This distinction matters for
the comparison with hyperbolic selection.

\smallhead{The mechanism}
Put $\delta=\sqrt h$ and $N=\log_2(1/\delta)$. A return to a small
neighborhood of a saddle launches a new excursion. On the way out,
noise of order $\delta$ is amplified by approximately $2^m$ over
$m$ turns. The path has to return through an interval of width
$\sqrt\delta$. If $m\sim aN$ with $1/2\le a\le1$, the logarithmic
cost per unit time is
\[
          (\log 2)\left(1-\frac{1}{2a}\right).
\]
We prove both inequalities in this formula. One of them allows arbitrary
combinations of excursions and arbitrary starting points. Smooth
changes of the return map and of the potential prescribe the shortest
affordable return at each scale. A local comparison then transfers
the resulting logarithmic rate to the discounted solution.

\section{Determination by invariant measures}\label{sec:principle}

We give the analytic facts for smooth periodic data $b,V$ with
$V\ge0$. Use smooth symmetric matrix fields $0<\Jq\le\Aq$ on
a flat torus, and write $|p|_\Aq^2=p^t\Aq p$. We allow
\begin{equation}\label{eq:pde}
  h u_h+|Du_h|_\Aq^2-b\cdot Du_h-V-h\divv(\Jq Du_h)=0 .
\end{equation}
The case $\Aq=\Jq=I$ suffices for Theorems~\ref{thm:uniform}
and \ref{thm:spectral}. The distinction between the matrices
will allow a metric of constant volume density in
Theorem~\ref{thm:metric}.

A probability is called admissible here if it is invariant under
the flow of $b$ and supported on $\{V=0\}$. In this convention the
drift is in the forward direction of the stochastic control problem.
The Lagrangian dual to $|p|_\Aq^2-b\cdot p-V$ is
$|v+b|_{\Aq^{-1}}^2/4+V$ and its zero-action orbits use the reverse
time direction.

\begin{lem}[Bounds]\label{lem:bounds}
Equation \eqref{eq:pde} has a unique smooth solution for $h>0$.
For $0<h\le1$ it satisfies $0\le h u_h\le\max V$ and
$\|Du_h\|_\infty\le C$. If a probability $\nu$ is stationary for
$h\divv(\Jq D\,\cdot\,)+B\cdot D$, with $B$ smooth, then
\begin{equation}\label{eq:stationary}
    h\int u_h\,d\nu
       \le\int\left(V+\tfrac14|B-b|_{\Aq^{-1}}^2\right)d\nu .
\end{equation}
\end{lem}
\begin{proof}
The maximum principle gives the value bounds and uniqueness.
At a maximum of $|Du_h|^2/2$, differentiating
the equation and applying the second derivative test gives, with
$p=Du_h$ and $S=D^2u_h$ at that point,
\[
        c h|S|^2\le C(|p|^3+|p|^2+|p|)+C h|S||p|.
\]
Indeed the derivatives of $\Aq$ give the cubic term, those of
the principal part $\Jq$ give the last term, and terms in $Sp$
vanish. Absorb half the left side. For large $|p|$, the equation
implies $h|\operatorname{tr}(\Jq S)|\ge c'|p|^2$, hence the
remaining left side is at least $c''|p|^4/h$. This proves the
gradient bound. For fixed $h$ use continuation from $V=0$ to
$V$ by multiplying $V$ by a number in $[0,1]$. The linearization
is invertible by the positive zeroth-order term and elliptic
theory. The bounds give uniform $W^{2,p}$ estimates for finite
$p>1$, then $C^{2,\alpha}$ bounds by Sobolev embedding and
Schauder theory, and smoothness by bootstrapping. This also
gives continuity with respect to $h>0$. Integrating the equation
against $\nu$ and completing a square proves \eqref{eq:stationary}.
\end{proof}

We use \eqref{eq:stationary} with the following product laws.
For coordinates $(r,t)$ use a smooth $J(r)$ with unique minimum
zero at $r_0$, take density proportional to $\exp(-J/h)$ in $r$
and uniform measure in $t$, and use
$B=-\Jq D J+\sigma\partial_t$ for any constant $\sigma$.
Stationarity follows by integration by parts. The same formula
works without a $t$ coordinate, omitting the last term. For $J$
equal to $a|r-r_0|^2$ locally, $a>0$, the second moment about
$r_0$ is $O(h/a)$, with an asymptotic constant depending only on
dimension. With a quartic minimum $|r-r_0|^4$, the moment of
order $k>0$ is $O(h^{k/4})$. These statements follow by rescaling,
with exponentially small contributions away from a fixed neighborhood.

\begin{lem}[Trace isometry]\label{lem:trace}
Suppose $\|u_h\|_\infty$ stays bounded as $h\downarrow0$.
If $u,v$ are two uniform limits, allowing even two different fixed
$\Jq$ for the same $\Aq,b,V$, then
\begin{equation}\label{eq:isometry}
       \max_q(u(q)-v(q))=\max_{\mu\ \mathrm{admissible}}
                             \int(u-v)\,d\mu .
\end{equation}
Each limit is constant on every periodic orbit of $b$ in $\{V=0\}$.
\end{lem}
\begin{proof}
For fixed $T>0$ every such limit has the formula
\begin{equation}\label{eq:dpp}
 u(q)=\min_{\substack{\gamma(0)=q\\ \gamma\ \mathrm{absolutely\ continuous}}}
 \left\{\int_0^T \left(V(\gamma)+\tfrac14
          |\dot\gamma-b(\gamma)|^2_{\Aq(\gamma)^{-1}}\right)ds
                              +u(\gamma(T))\right\}.
\end{equation}
For completeness, apply It\^o's formula to $e^{-hs}u_h(Y_s)$ for
\[
 dY_s=\big((b+h\divv\Jq)(Y_s)+a_s\big)\,ds
       +\sqrt{2h}\,\Jq^{1/2}(Y_s)dB_s,\qquad Y_0=q .
\]
Here $B_s$ is standard Brownian motion and
$(\divv\Jq)_i=\sum_j\partial_j\Jq_{ji}$. Completing the square
gives the infimum formula with expected discounted running cost
$V+|a|^2_{\Aq^{-1}}/4$ and terminal cost $e^{-hT}u_h$, with equality
at the bounded feedback $a_s=-2\Aq Du_h(Y_s)$, evaluating both
factors at the state. Against every deterministic control in
$L^2([0,T])$, Gronwall's inequality and the martingale maximal
inequality give expected uniform distance $O_T(\sqrt h)$ to
the ordinary equation $\dot\gamma=b(\gamma)+a_s$. Thus the
cost converges for each such control. Conversely, use the
optimal control paths as time functions in this ordinary
equation for each realization. The same distance estimate holds,
independently of the control. Since the optimal controls are
uniformly bounded, the expected cost difference tends to zero
also for the position-dependent quadratic form. Every such
ordinary path costs at least the deterministic infimum. This
proves \eqref{eq:dpp}. A minimizer exists by weak compactness
of bounded controls in $L^2$, uniform compactness of the paths
and lower semicontinuity of the integral. On a zero-cost periodic
orbit the value is nondecreasing forward, hence constant.

Start at a maximizer of $u-v$ and follow a minimizing path for $v$.
The path stays in the maximizing set by applying \eqref{eq:dpp}
to each initial segment. Its total running cost is at most
$2\|v\|_\infty$, independently of $T$. A limit of its occupation
probabilities as $T\to\infty$ is supported on $\{V=0\}$ and is
invariant under $b$. Indeed for every smooth test function $\phi$
the average of $D\phi\cdot b$ differs from
$(\phi(\gamma(T))-\phi(q))/T$ by $O_\phi(T^{-1/2})$ by
Cauchy--Schwarz. This proves \eqref{eq:isometry}.
\end{proof}

\section{A local survival estimate}\label{sec:transfer}

The exponential substitution admits two useful versions when the
quadratic form and the viscosity differ. Put
\[
  \Pq=\Aq-\Jq\ge0,\quad w_h=e^{-u_h/h},\quad
  b_0=b,\quad b_1=b-2\Pq Du_h,\quad
  V_0^{\rm loc}=V,\quad V_1^{\rm loc}=V+|Du_h|_\Pq^2 .
\]
For $e=0,1$ let $Q^e$ be the diffusion with generator
$\mathcal L_e=h\divv(\Jq D\,\cdot\,)+b_e\cdot D$. Write $M^e_s$
for its noise martingale $\sqrt{2h}\int_0^s\Jq^{1/2}(Q^e_r)dB_r$.
The It\^o drift is $b_e+h\divv\Jq$. Direct substitution gives
\begin{equation}\label{eq:linear}
  (\mathcal L_e+u_h-V_e^{\rm loc}/h)w_h
            =-(1-e)|Du_h|_\Pq^2\,w_h/h .
\end{equation}
At any bounded stopping time $\tau$, It\^o's formula therefore
gives
\begin{equation}\label{eq:fk}
 w_h(q)\ \ge\ \Ebb_q\left[\exp\left(\int_0^\tau
        (u_h-V_e^{\rm loc}/h)(Q^e_s)\,ds\right) w_h(Q^e_\tau)\right],
\end{equation}
with equality for $e=1$. The crucial control on the added drift is
\begin{equation}\label{eq:extra}
        |b_1-b|^2\le4\|\Pq\|_\infty (V_1^{\rm loc}-V).
\end{equation}

\begin{prop}[Transfer]\label{prop:transfer}
Assume the solutions of \eqref{eq:pde} are uniformly bounded. Let
$\Omega$ be the whole torus or an open set with
\begin{equation}\label{eq:boundary}
      \min_{\partial\Omega}u_h\ge\min_{\overline\Omega}u_h+\gamma
\end{equation}
for some $\gamma>0$ and all small $h$. Suppose that there is exactly
one admissible probability $\mu$ supported in $\overline\Omega$.
Write $m_h^*=\int u_h\,d\mu$.

Consider times $T=T_h\to\infty$ with $\sqrt h\,T\to0$, a fixed
sufficiently large $B>0$, and a tolerance $\rho_h\to0$.
Call a path of process $e$ good if it stays in $\Omega$ up to time
$T$ and
\begin{equation}\label{eq:good}
    \sup_{0\le s\le T}|M_s^e|\le\rho_h,\qquad
           \int_0^T V_e^{\rm loc}(Q^e_s)\,ds\le B h T .
\end{equation}
Write $Z_T^e(q,D)$ for the expectation of
$\exp(-\int_0^T V_e^{\rm loc}(Q^e_s)\,ds/h)$ restricted to good paths
with endpoint in $D$.
\begin{enumerate}
\item If $\rho_h^2/(hT^2)\to\infty$, then
\begin{equation}\label{eq:upperZ}
          m_h^*\ge -\frac1T\log\sup_{q\in\Omega}Z_T^1(q,\Omega)-o(1).
\end{equation}
\item For every nonempty compact $D=D_h\subset\Omega$,
\begin{equation}\label{eq:lowerZ}
          m_h^*\le -\frac1T\log\inf_{q\in D}Z_T^0(q,D)+o(1).
\end{equation}
One may retain just a subevent of the good returns on the right.
\end{enumerate}
\end{prop}
\begin{proof}
Uniformly on good paths the time average of $u_h$ is $m_h^*+o(1)$.
Indeed any limit of the occupation probabilities is supported
on $\{V=0\}\cap\overline\Omega$. The total variation of the
integrated extra drift $b_e-b$ is $O(\sqrt h\, T)$ by
\eqref{eq:extra} and Cauchy--Schwarz. For each fixed time length
$s_0$, every segment of that length differs from the deterministic
$b$-flow from its first point by at most
$C_{s_0}(\rho_h+\sqrt h\,T+hT)$ by Gronwall's inequality. Comparison
of time averages with their $s_0$-translates shows invariance.
Uniqueness gives the limit $\mu$. Precompactness of $u_h$ now
proves the assertion by the subsequence criterion.

For \eqref{eq:upperZ} use equality in \eqref{eq:fk} at a maximum of
$w_h$ on $\overline\Omega$, stopping at the first exit or at $T$.
After division by the maximum, the exit contribution is bounded
by $\exp(C T-\gamma/h)$ by \eqref{eq:boundary}. The ratio of the
endpoint value to the maximum is at most one for all the other
paths. The contribution with excessive running cost is at most
$\exp((C-B)T)$, and that of excessive noise at most
$C\exp(CT-c\rho_h^2/(hT))$ by the exponential martingale inequality
in each coordinate, since the quadratic variations are bounded
by $C h T$. Choose $B>C+1$. The sum of the three bounds is $o(1)$.
Thus
\[
              1\le o(1)+\exp((m_h^*+o(1))T)
                                  \sup_{q\in\Omega}Z_T^1(q,\Omega).
\]
For \eqref{eq:lowerZ} start at a minimum of $w_h$ on $D$ and retain
only good paths of process zero returning to $D$. The endpoint
ratio is at least one, proving the reverse rate bound.
\end{proof}

\section{A saddle and a quadratic return}\label{sec:flow}

We construct the local dynamics in variables $(x,y,z,t)$, with $t$
on a unit circle advancing at speed one and $z$ fixed. The first
two variables are in a Euclidean chart. For example take
$[-3,3]^2$ scaled by $1/20$ in a flat unit two-torus. Fixed scalings
of these variables and of $z$ will merely change three diffusion
coefficients below. The coordinate $z$ is real in the chart, with
zero in its interior. For a single global example take $z$ on a
circle and extend the coefficients periodically.

Let $\sigma=1/2$ and let $\theta(z)$ be smooth with
$0\le\theta\le 1/100$ and $\theta(0)=0$. Write $s=x-1$ on the
second of the following two boxes. We prescribe the time-one map
from phase zero by
\begin{equation}\label{eq:maps}
\begin{array}{lll}
 S:\quad |x|\le0.70,\quad |y|\le1.50
       &\longmapsto &(2x,\sigma y),\\
 E:\quad |s|\le0.03,\quad |y|\le0.03
       &\longmapsto &(s^2-y+\theta(z),1+s).
\end{array}
\end{equation}
Use a smooth periodic drift $\mathcal B$ in $x,y$ at rest outside
$1/4<t<3/4$. On a neighborhood of the entire motion of $S$ require
the linear equations
\begin{equation}\label{eq:linearS}
            \dot x=\ell(t)x,\qquad \dot y=-\ell(t)y,
       \qquad \int_0^1\ell=\log2 ,
\end{equation}
with $\ell$ smooth and nonnegative. We also require the planar drift
to be divergence free.

Here are explicit extension details. Keep $S$ fixed while rotating
the small box $E$ by a quarter turn about $(1,0)$. Translate its
center first to $(1,2)$, then to $(0,2)$. With this box at rest,
perform the linear motion \eqref{eq:linearS} of $S$, which ends
with $|y|\le0.75$. Now lower the center of the small box to $(0,1)$
and shear by adding $(y-1)^2+\theta(z)$ to its first coordinate.
This gives the second map in \eqref{eq:maps}. The two moving boxes
have positive clearance throughout, uniformly for the indicated range
of $\theta$. Use smooth time changes constant at the ends of the
subintervals. Each stage is a planar Hamiltonian motion for fixed
$z$, with the convention $(\partial_y H_0,-\partial_x H_0)$.
For example use $\ell(t)xy$ for \eqref{eq:linearS}, and a time
factor times $(y-1)^3/3+\theta(z)y$ for the shear. Translations
and rotation have linear and quadratic Hamiltonians, respectively.
Multiply the Hamiltonians by cutoffs equal to one on slightly
enlarged moving boxes and zero outside disjoint neighborhoods.
Taking the planar Hamiltonian vector field after cutting off gives
a globally divergence-free planar extension. Equivalently, do the
construction for the parameter $\theta\in[0,1/100]$ and then
substitute $\theta(z)$. This gives \eqref{eq:maps} and
\eqref{eq:linearS} on fixed enlarged neighborhoods. Over one
period starting at any phase in $[-1/50,1/50]$ the time-one maps
are unchanged, since the drift is at rest during the intervening
inactive times.

Let $P$ be smooth and nonnegative on the first two coordinates. Require
its zero set to consist of
\[
  S_0=\{|x|\le0.60,\ |y|\le1.25\}\quad\text{and}\quad (1,0),
\]
and take $P=s^4+y^4$ near $(1,0)$. Such a $P$ is obtained by flat
cutoffs on the sides of $S_0$ and smooth interpolation away from
the zero set. Fix a nonnegative smooth function $\chi$, supported
in $(1/20,1/8)$ and strictly positive on a nonempty subinterval.
The cost in this model is
\begin{equation}\label{eq:cost}
                  \cV=W(z)+\chi(t)P(x,y),
\end{equation}
where $W$ is smooth and vanishes precisely at $z=0$, with a flat
minimum there. One may increase this cost away from a neighborhood
of $z=0$. We call the interval of observation by $\chi$ the gate.

\begin{lem}\label{lem:orbit}
For the drift $(\mathcal B,0,1)$, the only invariant probability
supported on the zero set of \eqref{eq:cost} is uniform time measure
on
\[
                    \Gamma=\{x=y=z=0\}.
\]
\end{lem}
\begin{proof}
A complete trajectory in that zero set has $z=0$ and at integer
phases must lie in $S_0$ or at $(1,0)$, since the drift is at rest
in $x,y$ during the gate. The latter point maps to $(0,1)$ and
then converges to $(0,0)$ under the first map. It cannot be recurrent.
A bi-infinite trajectory staying in $S_0$ has $x=y=0$ by the two
multipliers. Recurrence thus gives the assertion. Equivalently the
only other zero trajectory in the section, up to integer shifts,
has backward points $(2^{-k},0)$ before its visit to $(1,0)$.
\end{proof}

\section{The cost per unit time}\label{sec:estimate}

In the coordinates of Section~\ref{sec:flow} let $Q=(X,Y,Z,t)$
have the stated drift in $X,Y,t$, with independent additive
Brownian noises $\delta\beta_\nu B^\nu$ for $\nu=x,y,t$ and fixed
positive $\beta_\nu$. All noise drivers are independent standard
Brownian motions. In this section time is denoted by $r$. In the
transverse coordinate allow
\begin{equation}\label{eq:transverse}
  dZ_r=dH_r+\delta^2 d(Q_r)\,dr+\delta\beta_z(Q_r)\,dB^z_r,
       \qquad |d|\le C,\quad 0<c\le\beta_z\le C .
\end{equation}
Here $d,\beta_z$ are smooth, and $H$ is an adapted continuous
finite variation process with $H_0=0$. In the applications it is
an integrated smooth feedback for each $\delta$. We only consider
strong solutions adapted to the driving Brownian motions. Write
$M^\nu$ for the four noise martingales, including the factor
$\delta$.
We work either on the whole
torus or with killing at the ends of a fixed open $z$-interval
containing zero. Write
\[
 N=\log_2(1/\delta),\qquad \frac12\le a(N)\le1,\qquad
 A(N)=N a(N),\qquad
 L(N)=(\log 2)\left(1-\frac{1}{2a(N)}\right).
\]
We use the following two hypotheses on the coefficients. Constants
may depend on the fixed model.
\begin{enumerate}
\item[(i)] For all sufficiently small fixed $\epsilon>0$ and all
fixed $C>0$, whenever $W(z)\le C\delta^{2-2\epsilon}$,
\begin{equation}\label{eq:affordable}
              \theta(z)\le C' 2^{-A(N)+C_0\epsilon N}
\end{equation}
for large $N$, with $C_0$ independent of $\epsilon,C$.
\item[(ii)] There is an integer $m=m(N)$ with
$A(N)+\sqrt N\le m=A(N)+o(N)$. There is an interval
$I_N$ tending to zero, of length at least $cN^{-k}$ for some fixed
$c,k>0$, on which $\theta$ is constant and
\begin{equation}\label{eq:plateau}
                 \sup_{I_N}|\theta-2^{1-m}|\le C\delta,\qquad \sup_{I_N} W=o(\delta^2).
\end{equation}
\end{enumerate}
The cost $\cV$ can include the nonnegative increase allowed after
\eqref{eq:cost}, vanishing identically for $z$ near zero.

Fix positive $B_0,C_1$ and put $\rho=\delta^{1-\epsilon}$. For a
time $T$ the event $\mathcal G_T$ requires no killing up to $T$,
\begin{equation}\label{eq:scaledgood}
  \max_\nu\sup_{0\le r\le T}|M^\nu_r|+\int_0^T|dH_r|\le C_1\rho,
       \quad \int_0^T\cV(Q_r)\,dr\le B_0\delta^2T .
\end{equation}
Write
\[
 \cZ_T(q,D)=\Ebb_q\left[\exp\left(-\delta^{-2}\int_0^T\cV(Q_r)\,dr
           \right)\one_{\mathcal G_T}\one_{\{Q_T\in D\}}\right].
\]

\begin{prop}[Two bounds on finite time intervals]\label{prop:cost}
For $K\ge1$ fixed and $T=KN$, hypothesis (i) gives
\begin{equation}\label{eq:lowercost}
 -T^{-1}\log\sup_q\Pbb_q(\mathcal G_T)
      \ \ge\ L(N)-C_2(\epsilon+K^{-1})-o(1).
\end{equation}
Here $C_2$ is independent of $K$ and of sufficiently small $\epsilon$.
Under (ii), with $H\equiv0$, there are nonempty compact sets $D_N$ in the interior
such that for $T=m+1$,
\begin{equation}\label{eq:uppercost}
 -T^{-1}\log\inf_{q\in D_N}\cZ_T(q,D_N)
                  \ \le\ L(N)+o(1).
\end{equation}
In both estimates $o(1)$ is as $\delta\to0$, keeping the other
parameters fixed.
\end{prop}

\subsection{Restriction of the possible visits}

We first prove \eqref{eq:lowercost}. Work on $\mathcal G_T$. There
is a time with $W(Z_r)\le B_0\delta^2$. The oscillation of the $z$
coordinate is $O(\rho)$ by \eqref{eq:transverse} and
\eqref{eq:scaledgood}. For smooth
nonnegative $W$ with bounded second derivative, $\sqrt W$ is
Lipschitz. This follows by Taylor's inequality giving
$|W'|^2\le2\|W''\|_\infty W$ on a periodic extension, or locally
on a compact subinterval about zero. Thus $W(Z_r)\le C\rho^2$
throughout, and \eqref{eq:affordable} applies.

Choose $r_0\in[0,1)$ deterministically from the starting phase so that
$t(0)+r_0=0$ modulo one. Set $n=\lfloor T-r_0\rfloor$. Use samples
at $r_j=r_0+j$, $0\le j<n$, and write $x_j,y_j$ for their first
two coordinates in the chart. We justify that they are in this chart.
The phase is within $O(\rho)$ of its deterministic value throughout.
Each full step has a fixed subinterval in the gate with $\chi$ bounded
below. Somewhere on that subinterval $P\le C\delta^2 T$. Up to
that point the first two drifts have been at rest since $r_j$.
Compactness and the definition of $P$ show that the sample must
satisfy one of
\begin{equation}\label{eq:letters}
 \begin{split}
 S:\quad & |x_j|\le0.65,\quad |y_j|\le1.4 ,\\
 E:\quad & |x_j-1|\le C\sqrt{\rho},\quad |y_j|\le C\sqrt{\rho} .
 \end{split}
\end{equation}
Here $\delta\sqrt T=o(\rho)$. These conditions label the samples
unambiguously.

By Gronwall's inequality on each step, the path stays within $C\rho$
of the deterministic motion starting from the sample with phase
zero. In particular it stays on the prescribed enlarged tubes. In an
$S$ step it obeys exactly \eqref{eq:linearS} with its actual stochastic
phase and the additive noises. No reduction modulo the torus periods
is needed along these steps. The two maps give
\begin{equation}\label{eq:recur}
 \begin{split}
 S:\quad & x_{j+1}=2x_j+O(\rho),\qquad
                  y_{j+1}=y_j/2+O(\rho),\\
 E:\quad & x_{j+1}=(x_j-1)^2-y_j+\theta(Z_{r_j})+O(\rho),
                   \qquad y_{j+1}\ge1/2 .
 \end{split}
\end{equation}
After the first $E$ visit, at every subsequent sample we have
$y_j\ge-C\rho$, by the contracting recurrence and the positive reset.
This one-sided estimate is important since the gate alone gives
only $y_j\ge-C\sqrt\rho$. Thus at an $E$ visit other than the first,
\[
             x_{j+1}\le C(\rho+2^{-A(N)+C_0\epsilon N}).
\]
If there are $l$ letters $S$ from this output to the next $E$
visit, its input has to satisfy
$1/2\le C2^l(\rho+2^{-A(N)+C_0\epsilon N})$. In particular
\begin{equation}\label{eq:gap}
               l\ge(a(N)-C_3\epsilon)N
\end{equation}
for large $N$, where $C_3$ is fixed. For sufficiently small
$\epsilon$, $a(N)-C_3\epsilon\ge1/4$. The number $p$ of letters
$E$ is at most $2+T/((a(N)-C_3\epsilon)N)$.

\subsection{The probability of an itinerary}

Fix the whole phase noise path satisfying its bound in
\eqref{eq:scaledgood}. The remaining Brownian motions are independent
of this choice. For a run of $l\ge1$ consecutive letters $S$, consider
the auxiliary linear equation on $\R$ for the expanding coordinate
starting at the run's initial sample $r$. Its value at $r+l$ is
\begin{equation}\label{eq:gauss}
   \exp\left(\int_r^{r+l}\ell(t(v))\,dv\right)X_r+
     \delta\beta_x\int_r^{r+l}
       \exp\left(\int_w^{r+l}\ell(t(v))\,dv\right)dB_w^x .
\end{equation}
Conditionally on the history up to $r$ and the phase path, this is
Gaussian with standard deviation between $c\delta2^l$ and
$C\delta2^l$. Indeed the first exponent is $l\log 2+O(l\rho)$,
and for any $w$ the exponent in the stochastic integral is
$(r+l-w)\log 2+O(1+l\rho)$. Here $l\rho=o(1)$.

For an $S$ run ending at a letter $E$, its terminal coordinate has
to lie in an interval of length $C\sqrt\rho$. The conditional
probability of this constraint on \eqref{eq:gauss} is at most
\[
             C 2^{-l+(1/2+\epsilon/2)N}.
\]
For the last run, if the word ends in $S$, use only that the
coordinate at its final sample is bounded, using $l-1$ linear
steps. This costs a factor at most $C 2^{-l+N}$. Both bounds
remain valid for empty runs, and the second for $l=1$.

These are inclusions in events for the unrestricted linear noise
increments. In particular we have not conditioned the Gaussian
in \eqref{eq:gauss} to stay in a tube, or even to satisfy the noise
bound. For a fixed word, impose the indicated terminal constraints
on the auxiliary solutions, starting each at the actual position
at the beginning of its run. One can give the initial coordinate an
arbitrary value if outside the chart. The constraints are measurable
at the respective end times, with uniform conditional bounds at
the start times. Successive conditioning therefore multiplies the
bounds. The $E$ steps themselves require no probability estimate.
Summing the run lengths, the probability of the good event with
that word is at most
\[
                 C^{p+1}2^{-n+p+(1/2+\epsilon/2)Np+N}.
\]
For fixed $K$ the number of possible words is polynomial in $n$ by
\eqref{eq:gap}. Taking logarithms after summing and integrating in
the phase path gives the lower rate bound
\[
   (\log 2)\left(1-\frac{1/2+\epsilon/2}{a(N)-C_3\epsilon}
                         -\frac{3}{K}\right)-o(1).
\]
Since $a(N)\ge1/2$, this proves \eqref{eq:lowercost}.

\subsection{Returns from a plateau}

For \eqref{eq:uppercost}, use the interval $I_N$ of (ii), and let
$J_N$ be its closed middle half. Take
\begin{equation}\label{eq:D}
 D_N=\left\{|x-1|\le\sqrt\delta,\quad |y-2^{-m}|\le\delta,\quad
          z\in J_N,\quad |t|\le1/100\right\},
\end{equation}
where phase is measured about zero on the circle. Start at any
point of $D_N$ and run for $T=m+1$ units of time.

First work with the shift frozen at its constant value on $I_N$.
In this auxiliary model the paths in $X,Y,t$ are independent of
the transverse noise driver. Impose on the phase noise that the
supremum of its displacement on the first unit interval is at most
$C_4\delta$, on $[0,T]$ at most $m^2\delta$, and that the phase
returns to the interval in \eqref{eq:D} at $T$. The probability
is bounded below independently of the starting point. At this
integer time the free endpoint is a centered Gaussian displacement
of order $\delta\sqrt T$ from the initial phase. Even at an
endpoint of the interval, one inward half of the Gaussian up to a
vanishing tail is allowed. Subtract the first-interval failure
probability with $C_4$ large, and the full-interval failure
probability $O(\exp(-c m^3))$. Impose the first-unit bound
$C_4\delta$ also on the two planar noise displacements, still with
uniformly positive probability.
By \eqref{eq:maps}, the plateau and Gronwall's inequality on that
unit interval, the shift $2^{1-m}+O(\delta)$ combines with
$-Y_0=-2^{-m}+O(\delta)$ to give
\begin{equation}\label{eq:postE}
    X_1=2^{-m}+O(\delta),\qquad Y_1=1+O(\sqrt\delta).
\end{equation}
This comparison uses the exact deterministic time-one map at the
initial phase, which can differ from zero by $1/100$.

Fix the phase path and the planar first-unit history satisfying
these conditions. For the next $m$ steps use auxiliary independent
linear equations for $X,Y$ on the line. In every unit the integral
of $\ell$ is $\log 2$ up to $O(m^2\delta)$.
By \eqref{eq:gauss} and \eqref{eq:postE}, the mean and standard
deviation of the final expanding coordinate satisfy
\begin{equation}\label{eq:finalX}
  |\Ebb X_T-1|\le C(m^3\delta+2^m\delta),\qquad
       c2^m\delta\le\operatorname{sd}(X_T)\le C2^m\delta .
\end{equation}
These are conditional moments of the auxiliary solution. Since
$m\ge N/2$, the interval of radius $\sqrt\delta$ has radius at
most a fixed multiple of this standard deviation, and its center
is within a fixed number of standard deviations of the mean.
Its probability is at least $c2^{-m+N/2}$. The contracting
coordinate has mean $2^{-m}(1+O(\sqrt\delta+m^3\delta))
=2^{-m}+O(\delta)$ and standard deviation between $c\delta$
and $C\delta$, using the last unit for the lower bound. Thus
$|Y_T-2^{-m}|\le\delta$ has probability at least $c$.
From the product bound subtract the probability that either of
the two noise displacements measured from time one exceeds
$m^2\delta$ in supremum. This loss is $O(\exp(-c m^3))$, negligible
even compared with $2^{-m+N/2}$ since $m\le N+o(N)$.

It remains to check that these successful auxiliary paths actually use
the linear dynamics. On a single step the noise error at every time,
relative to the linear ordinary equation with the given phase path,
is $O(m^2\delta)$ by Gronwall's inequality. For integer times
$1\le i<T$ the auxiliary recurrences therefore take the form
\[
 X_{i+1}=(2+O(m^2\delta))X_i+O(m^2\delta),\qquad
 Y_{i+1}=(\sigma+O(m^2\delta))Y_i+O(m^2\delta).
\]
Solve the first recurrence backwards from the prescribed final
interval, and the second forwards from \eqref{eq:postE}. Both are
now contractions, giving
\[
   X_i=2^{-(T-i)}+O(\sqrt\delta+m^2\delta),\qquad
   |Y_i|\le1+O(\sqrt\delta+m^2\delta),\quad 1\le i<T .
\]
Thus at these inputs $|X_i|\le0.55$ and $|Y_i|\le1.15$ for small
$\delta$. On each step the auxiliary paths stay in the enlarged
linear tubes by the same one-step estimate and the phase bound.
Uniqueness of solutions identifies them with the genuine paths,
step by step.

We now impose the transverse conditions. Conditional on the three
other Brownian paths, solve \eqref{eq:transverse} with $H=0$ in
the frozen model. The coefficients in this one-dimensional
equation are functions of time and $Z$, with the same bounds as
before, since the other three coordinates have already been
determined. Extend the coefficients boundedly with positive noise
coefficient outside the band if necessary. Write $M=M^z$ and
$R=\delta\sqrt T$. Conditionally,
\[
 \Ebb M_T=0,\qquad cR^2\le\Ebb M_T^2\le CR^2,\qquad
                   \Ebb M_T^4\le CR^4 .
\]
These follow by It\^o isometry and the fourth-moment formula.
Interpolation gives $\Ebb |M_T|\ge cR$, so both positive and
negative parts have expectation at least $cR/2$. Consequently
either specified sign with $c_5 R\le |M_T|\le C_5'R$ has
probability at least $c_6>0$, by taking $c_5$ small, $C_5'$ large
and bounding the tails by the second moment. Choose the sign
directed into the longer portion of $J_N$ from the starting point.
The drift displacement is $O(\delta^2T)=o(R)$ and $|J_N|\gg R$.
Subtracting the probability of $\sup_{r\le T}|M_r|>m^2\delta$,
which tends to zero by the maximal inequality, leaves uniformly
positive conditional probability of ending in $J_N$ while staying
in $I_N$ throughout. On this event the frozen and actual equations
agree up to $T$ by pathwise uniqueness. This step uses no
independence between the transverse diffusion coefficient and
the planar path.

The gate is passed during the inactive part of each step. On steps
starting at $1,\ldots,T-1$ the first two coordinates stay in $S_0$
during the gate, so $P=0$. On the first step, $P=O(\delta^2)$
there by \eqref{eq:D} and the first-unit noise bounds. There are
no further gate passages. The integral of the remaining cost divided
by $\delta^2$ is $o(T)$ by \eqref{eq:plateau}. The paths satisfy
\eqref{eq:scaledgood} for any fixed positive $B_0,C_1$ and small
$\delta$. Altogether,
\[
               \inf_{q\in D_N}\cZ_T(q,D_N)
                  \ \ge\ c2^{-m+N/2}\exp(-O(1)-o(T)).
\]
As $m=Na(N)+o(N)$, this is \eqref{eq:uppercost}. The proof
of Proposition~\ref{prop:cost} is complete.

\begin{remark}
The extra margin of at least $\sqrt N$ in $m$ makes it possible to have cost
$o(\delta^2)$ on the plateau itself, with no change in the limiting
formula. The estimate \eqref{eq:finalX} allows $2^m\delta$ to grow.
For such $m$ the final interval is a rare event for the auxiliary
linear equation. The backward contraction is what keeps the
successful paths in the prescribed chart.
\end{remark}

\section{Prescribing the cost at every scale}\label{sec:weights}

We first give a construction for a single prescribed scalar function.
The extra freedom used for a family of functions will be described
in Section~\ref{sec:coding}.

\subsection{Smoothness conventions}

Write $\reg=\bigcap_{s>1}G^s$ for the class in
Theorem~\ref{thm:reg}. We use it locally on compact coordinate
sets, with uniform constants when a family is specified. We record
some elementary details to address the accumulation of supports.

Products, compositions and reciprocals bounded away from zero
preserve $\reg$. For compositions, after division by $r!$ the
chain rule is bounded, up to factors exponential in $r$, by a sum
over $j_1+\cdots+j_l=r$ with positive parts of terms
$(l!\prod_i j_i!)^{s-1}$. These are at most $(r!)^{s-1}$ since
$l!\prod_i j_i!\le r!$, and there are at most $2^{r-1}$ ordered
compositions. This argument works with norms of multilinear
derivatives. Analytic outer functions on a neighborhood of a
compact range are allowed. Integration of a function of one
variable also preserves the bounds.

A useful cutoff ingredient is
\begin{equation}\label{eq:omega}
 \omega_0(v)=
 \begin{cases}
    \exp(-\exp(1/v^2))&v>0,\\
    0&v\le0 .
 \end{cases}
\end{equation}
For $v>0$ small, in a complex disk of radius $c v^3$ about $v$,
the real part of $\exp(1/w^2)$ is at least $c'\exp(1/v^2)$.
This follows by bounding $|1/w^2-1/v^2|$ by a small constant.
Cauchy's estimate bounds the $r$-th derivative by
\[
       r!(C v^{-3})^r\exp(-c'\exp(1/v^2)).
\]
It tends to zero at zero for every $r$. Its supremum is bounded
by $C^{r+1}r!(1+\log(r+2))^{3r/2}$, by maximizing
$u^{3r/2}\exp(-c'e^u)$ for $u>0$. This gives $\omega_0\in\reg$.
Ratios such as $\omega_0(v)/(\omega_0(v)+\omega_0(1-v))$ give
step functions with a smooth transition. These supply all the
fixed cutoffs in Section~\ref{sec:flow}, including a function $P$
with the stated zero set. For instance add the one-sided functions
of the signed distances beyond the four sides of $S_0$, patch to
a positive constant away from this box, and insert $s^4+y^4$ by
a second cutoff at the other zero. The moving boxes there use
explicit translations, rotations, scalings and a shear, with
explicit inverses. Pulling cutoffs along these maps and using
smooth time changes built from \eqref{eq:omega} produces a drift
in $\reg$, jointly in position, phase and the shift parameter.

We also use the elementary estimate, for fixed $b,c>0$,
\begin{equation}\label{eq:absorb}
   \sup_{u\ge1} u^{b(r+1)}\exp(-c e^u)
          \le C_\eta^{r+1}(r!)^\eta
                         \qquad(\eta>0).
\end{equation}
The same maximization proves it. Thus the loss from rescaling a
fixed cutoff by an inverse length polynomial in $u$ can be absorbed
in an arbitrarily small increase of Gevrey order if the amplitude
is bounded by $C\exp(-c e^u)$. To get the desired order $s>1$
start with any order strictly between $1$ and $s$.

\subsection{Choosing the short returns}

Let $g:[1,\infty)\to[0,1]$ be Lipschitz as a function of $\log N$
with Lipschitz constant at most $1/8$. Define
\begin{equation}\label{eq:inverse}
    a(N)=\frac{1}{2-g(N)},\qquad A(N)=N a(N),\qquad f=A^{-1}.
\end{equation}
Then $1/4\le A'\le2$ almost everywhere, $A$ is strictly increasing,
and $M\le f(M)\le2M$ for $M\ge1$. In particular
\begin{equation}\label{eq:target}
                   L(N)=\cd\, g(N),\qquad \cd=\tfrac12\log 2 .
\end{equation}

Take the sequence of distinct integer scales
\begin{equation}\label{eq:scales}
       M_k=\lceil \exp(\sqrt k)\rceil,\qquad
       U_k=\left[\frac1k,\frac1k+\frac1{8k^2}\right],
                     \qquad k\ge k_0 .
\end{equation}
Here $k_0$ is a sufficiently large absolute integer. The intervals
$U_k$ are disjoint, $M_{k+1}/M_k\to1$, and $M_k$ grows faster than
any power of $k$. Choose a smooth positive background away from
zero, flat at zero, for example $W_*(z)=\omega_0(z^2)$ near
zero, extended positively in $\reg$ to the rest of the coordinate
range. It satisfies
\[
                    \sup_{U_k} W_*=o(2^{-5M_k}).
\]
Use two fixed cutoffs $0\le\phi,\psi\le1$ in $\reg$, supported
in the interior of $[0,1]$, with $\phi=1$ on the middle third and
$\psi=1$ on a neighborhood of $\supp\phi$. Denote their rescalings
from $[0,1]$ to an interval $U$ by $\phi_U,\psi_U$, extended by zero.
Set
\begin{equation}\label{eq:scalarbumps}
   \theta(z)=\sum_{k\ge k_0}2^{1-M_k}\phi_{U_k}(z),\qquad
   W(z)=W_*(z)+\sum_{k\ge k_0}2^{-2 f(M_k)}\psi_{U_k}(z).
\end{equation}
These functions are in $\reg$ and are flat at zero. Indeed every
fixed derivative of each sum tends to zero there and away from zero
there is at most one nonzero summand at any point. For the uniform
bounds use \eqref{eq:absorb} with $u=\sqrt k$. The argument
continues to apply if each interval is divided into polynomially
many equal parts with separate bumps of amplitudes $O(2^{-cM_k})$.
All the bounds are uniform over $g$.

\begin{lem}\label{lem:weights}
For the data \eqref{eq:scalarbumps}, hypotheses (i) and (ii) of
Section~\ref{sec:estimate} hold with \eqref{eq:inverse}.
\end{lem}
\begin{proof}
If $\theta(z)>0$, then for the associated $M=M_k$ one has
$W(z)\ge 2^{-2 f(M)}$. Thus $W(z)\le C\delta^{2-2\epsilon}$
implies $f(M)\ge (1-\epsilon)N-O_C(1)$. Applying $A$ gives
$M\ge A(N)-2\epsilon N-O_C(1)$ and proves (i).
Choose $m$ to be the first $M_k$ at least $A(N)+\sqrt N$.
Then $m=A(N)+o(N)$ and $f(m)\ge N+\sqrt N/2$. On the middle
third of the corresponding $U_k$,
\[
   \theta=2^{1-m},\qquad
   W\le o(2^{-5m})+2^{-2N-\sqrt N}=o(\delta^2).
\]
The length is bounded below by an inverse power of $N$, since
$k=O((\log N)^2)$. This proves (ii).
\end{proof}

\section{Reading the value on an orbit}\label{sec:local}

Here we return to physical coordinates on the flat four-torus. Place
a model of Section~\ref{sec:flow} in a band $\Omega$ with transverse
coordinate $Z=(z-z_0)/d_0$, $|Z|<1$, where $d_0>0$ is fixed.
Alternatively take the single whole-torus model with $Z=z$ on
a circle. The first two coordinates use the fixed change of chart
in Section~\ref{sec:flow}. In local coordinates suppose that
\begin{equation}\label{eq:speed}
              b=s(\mathcal B,0,1),\qquad V=s^2\cV ,
\end{equation}
where $s>0$ is a fixed speed and the vector field is written in
the changed coordinates. The potential may include the increase
away from the central transverse slice as before. Let $\mu$ be
uniform time measure on the central periodic orbit $\Gamma$.
In this and subsequent applications of \eqref{eq:pde} take, in
the original physical coordinates,
\begin{equation}\label{eq:matrices}
  \Aq=\operatorname{diag}(1,1,\lambda,1),\qquad
  \Jq=\operatorname{diag}(1,1,\lambda',1),\qquad
                      1\le\lambda'\le\lambda\le4 ,
\end{equation}
where $\lambda,\lambda'$ are fixed smooth functions. The prime
here distinguishes two functions.

\begin{prop}[Orbit formula]\label{prop:orbit}
Suppose \eqref{eq:boundary} holds in the band case, the solutions
of \eqref{eq:pde} are uniformly bounded, and the hypotheses of
Proposition~\ref{prop:cost} hold with \eqref{eq:inverse}.
Then
\begin{equation}\label{eq:orbit}
 \sup_{q\in\Gamma}\left|u_h(q)-s\cd\,g\left(\log_2(1/\sqrt h)\right)\right|
                         \longrightarrow0 .
\end{equation}
\end{prop}
\begin{proof}
Lemma~\ref{lem:orbit} gives uniqueness of the admissible probability
in the closed region, where in the band case we use the same
coefficients up to its boundary with $W>0$ there. Rescale time by
$r=s\,t_{\rm phys}$ and put
\[
           \delta=\sqrt{h/s},\qquad N=\log_2(1/\delta).
\]
For either process of Section~\ref{sec:transfer} the noise
after Brownian scaling has the form in Section~\ref{sec:estimate},
with constant positive coefficients in the first two variables
and phase. The term $h\divv\Jq$ gives only a drift of order
$\delta^2$ in $Z$. The additional drift $b_1-b$ is also purely
transverse and gives $dH$ in \eqref{eq:transverse}. For process
zero $H=0$. In the local variables the basic potential satisfies
\[
 \frac1h\int_0^{T/s} V(Q_{t_{\rm phys}})\,dt_{\rm phys}
                =\delta^{-2}\int_0^T\cV(Q_{r/s})\,dr .
\]
For \eqref{eq:upperZ} use times $T/s$ with $T=KN$ and physical
tolerance $\delta^{1-\epsilon}$. The noise and cost bounds imply
\eqref{eq:scaledgood} with suitable fixed constants, since
$V_1^{\rm loc}\ge V$ and on good paths
$\int_0^T |dH|\le C\delta T=o(\delta^{1-\epsilon})$ by
\eqref{eq:extra}. The ratio
of squared tolerance to $h(T/s)^2$ tends to infinity. Dropping
the weight, which is at most one, and using \eqref{eq:lowercost}
gives
\[
     s^{-1}\int u_h\,d\mu\ge \cd\, g(N)
                     -C_2(\epsilon+K^{-1})-o(1).
\]
For \eqref{eq:lowerZ} use $T=m+1$ and the returns to \eqref{eq:D}.
They satisfy the required bounds with any fixed positive constants
after rescaling, and \eqref{eq:uppercost} gives the reverse
inequality with error $o(1)$. Send $K$ to infinity and $\epsilon$
to zero after taking limits in $h$. The argument of $g$ in
\eqref{eq:orbit} differs from $N$ by a fixed additive constant.
The Lipschitz bound in $\log N$ makes the difference of the
values tend to zero. Finally the oscillation of $u_h$ on
$\Gamma$ tends to zero by compactness and Lemma~\ref{lem:trace}.
\end{proof}

We give a bound for ensuring the boundary hypothesis independently
in many disjoint bands. In its statement the functions $W,\theta$
are flat at the central point, and the cost near $Z=0$ is precisely
\eqref{eq:cost}.
\begin{lem}[Central bound]\label{lem:central}
For models \eqref{eq:speed}, there is an absolute constant $C_5$
depending only on the fixed first two coordinate scales and local
drift in \eqref{eq:linearS}, such that
\[
              \limsup_{h\downarrow0}\frac1s\int u_h\,d\mu\le C_5 .
\]
The bound is independent of the width, the speed, the functions
in \eqref{eq:matrices} and the
extension of the coefficients outside the central neighborhood.
The limiting operation is for a fixed band and fixed coefficients.
\end{lem}
\begin{proof}
Use \eqref{eq:stationary} in the physical coordinates, with
$r$ the first three coordinates, $r_0$ their value on $\Gamma$,
$J=s|r-r_0|^2$ locally and constant phase speed $s$. Near the
orbit, $|B-b|\le C s|r-r_0|$ with an absolute constant since the
spatial drift in the first two variables is linear there, and
$V=s^2 o(|r-r_0|^2)$ for each fixed model. Thus
\[
       \int\left(V+\tfrac14|B-b|_{\Aq^{-1}}^2\right)d\nu
                           \le C s h+o(h).
\]
The tails away from the neighborhood are exponentially small
for this fixed band. By the uniform gradient bound, $\int u_h\,d\nu$
differs from $\int u_h\,d\mu$ by $o(1)$. This proves the claim.
\end{proof}

\section{A critical value without a first derivative}\label{sec:spectral}

For $H$ as in \eqref{eq:H}, let $k_h$ be the constant for the
undiscounted equation in Theorem~\ref{thm:spectral}. The change
$v_h=-h\log\varphi_h$ gives the principal eigenvalue problem
\begin{equation}\label{eq:eigen}
   (-h\Delta-b\cdot D+V/h)\varphi_h=r_h\varphi_h,\qquad
                 \varphi_h>0,\quad r_h=-k_h/h .
\end{equation}
One can obtain $k_h$ without spectral assumptions. At fixed $h$
solve the equation with positive discount $\lambda$ in place of
the coefficient of $u$ in \eqref{eq:discount}. The proof of
Lemma~\ref{lem:bounds} gives $0\le\lambda u\le\max V$ and
gradient bounds uniform for $0<\lambda\le1$. Subtract the value
at one point and take a smooth subsequential limit as
$\lambda\downarrow0$ using the elliptic estimates there. The
constant is the limit of minus $\lambda$ times the subtracted
value. Comparing at extrema of differences gives uniqueness
of the constant and the strong maximum principle gives uniqueness
up to constants of the solution. In particular $r_h\ge0$.

\begin{prop}[Comparison at a unique measure]\label{prop:compare}
Suppose \eqref{eq:discount} has uniformly bounded solutions as
$h\downarrow0$, and there is a unique admissible probability
$\mu$. Then
\begin{equation}\label{eq:mean}
                        r_h=\int u_h\,d\mu+o(1).
\end{equation}
\end{prop}
\begin{proof}
For any stationary probability $\nu$ for $h\Delta+B\cdot D$ write
\[
        I(B,\nu)=\int\left(V+\tfrac14|B-b|^2\right)d\nu .
\]
There is such a probability for every smooth $B$, for instance by
time averaging the laws of the corresponding diffusion on the
compact torus. By completing squares in the two equations,
\[
 \begin{split}
 I(B,\nu)&=h\int u_h\,d\nu
               +\tfrac14\int|B-b+2Du_h|^2\,d\nu,\\
 I(B,\nu)&=h r_h+\tfrac14\int|B-b+2Dv_h|^2\,d\nu .
 \end{split}
\]
Use the two feedbacks $B_u=b-2Du_h$, $B_v=b-2Dv_h$ and associated
stationary laws $\nu_u,\nu_v$. It follows that
\begin{equation}\label{eq:squeeze}
             \int u_h\,d\nu_v\le r_h\le\int u_h\,d\nu_u .
\end{equation}
Both costs are $O(h)$. Any limit of these laws is supported on
$\{V=0\}$ and invariant under $b$, since for smooth $\phi$
\[
   \left|\int b\cdot D\phi\,d\nu\right|
       \le h\|\Delta\phi\|_\infty+
                  2\|D\phi\|_\infty\sqrt{I(B,\nu)} .
\]
Uniqueness and precompactness of the functions $u_h$ now give
\eqref{eq:mean}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spectral}]
Take the whole-torus example with speed one and \eqref{eq:scalarbumps}.
For any allowed $g$, Lemma~\ref{lem:central} and the gradient
bound imply uniform boundedness of $u_h$. Lemma~\ref{lem:orbit}
gives the unique admissible measure $\mu$. The critical value is
zero by testing with the constant function for one inequality
and integrating $H(q,Df)$ against $\mu$ for the other. The
Lagrangian $|v+b|^2/4+V$ is nonnegative. It has a zero-action
invariant probability on $\Gamma$ with $v=-b$, since there
$DV=0$ and the momentum-zero Hamiltonian trajectory follows
$-b$. Every minimizing probability must satisfy these same
pointwise equalities $v=-b$ and $V=0$ almost surely. Its projection
is admissible and hence it is the stated probability.

By Propositions~\ref{prop:orbit} and \ref{prop:compare},
\begin{equation}\label{eq:rate}
      -k_h/h=r_h=\cd\,g(\log_2(1/\sqrt h))+o(1)
                          =u_h(q)+o(1)\qquad(q\in\Gamma).
\end{equation}
For instance take
\[
          g(N)=\tfrac12\left(1+\sin(\log\log(N+e^4))\right).
\]
Its derivative with respect to $\log N$ has magnitude at most
$1/8$ and its cluster set is $[0,1]$. This proves \eqref{eq:ranges}.
In \eqref{eq:isometry} the maximum and minimum of any difference
of limits coincide because the admissible probability is unique.
This proves the assertion about additive constants.
\end{proof}

The normalized solutions $v_h-v_h(q_0)$ of the undiscounted
problem in this example converge. Indeed the gradient argument of
Lemma~\ref{lem:bounds} applies using $k_h=O(h)$. The limiting
formula \eqref{eq:dpp} follows as there, with the added constant
$k_h$ in the running cost and no discount, and hence so does
the uniqueness up to constants. Thus convergence of normalized
correctors can coexist with the entire interval of slopes
\eqref{eq:ranges}.

\section{Encoding a continuum in one real number}\label{sec:coding}

Let $\mathcal Q=[0,1]^{\N}$ with
$d_{\mathcal Q}(v,w)=\sum_{i\ge1}2^{-i}|v_i-w_i|$.
Every continuum embeds in $\mathcal Q$. For example take distances
to a countable dense subset in a compatible metric of diameter at
most one. The resulting continuous map separates points and the
domain is compact.

For each $l\ge1$ let $Q_l\in\mathcal Q$ have its first $l$
coordinates in the grid
$\{j/(2^l-1):0\le j<2^l\}$ and all remaining coordinates zero.
The choice of $Q_l$ takes $l^2$ bits. Concatenating these blocks
for $l=1,2,\ldots$ gives a sequence of bits $(d_j)_{j\ge1}$.
Realize the sequences as numbers in the compact set
\begin{equation}\label{eq:cantor}
  \mathcal C=\left\{c=\sum_{j\ge1}d_j 2^{-D_j}:
          d_j\in\{0,1\},\quad D_j=2^{2^j}\right\}\subset[0,1].
\end{equation}
First disagreement at index $j$ implies distance at least
$2^{-D_j}/2$, by summing the remaining tail. In particular
the representation is unique.

Set
\[
          R_l=2^{\,2^{\,2^{(l+3)^4}}}.
\]
For $c\in\mathcal C$ define $g(N,c)=(g_i(N,c))_{i\ge1}$ to equal
$Q_1$ up to $R_1$ and to interpolate linearly in $\log N$
from $Q_l$ to $Q_{l+1}$ on $[R_l,R_{l+1}]$. Each coordinate
has Lipschitz constant at most $1/8$ in $\log N$. The large
numbers here allow separation of the bits at a prescribed scale.

\begin{lem}\label{lem:continuum}
Every subcontinuum $K\subset\mathcal Q$ is the cluster set of
$g(N,c)$ as $N\to\infty$ for some $c\in\mathcal C$.
\end{lem}
\begin{proof}
For each $n$ choose a finite $1/n$-net in $K$. Starting at any
point of $K$, visit all points of this net successively using
finite chains in $K$ with steps less than $1/n$. Such chains
exist since reachability by these chains partitions $K$ into
relatively open sets. Proceed to the next net, starting from
the last point reached, including at least one entry per net.
This gives a sequence in $K$ with successive distances tending
to zero and cluster set $K$. Round its $l$-th point to the
allowed grid for $Q_l$, with the prescribed zero tail. The
rounding errors tend to zero in $d_{\mathcal Q}$, so the two
properties persist. Each line segment used in the interpolation
is within the corresponding step size of its first endpoint.
This proves the claim without any path connectedness hypothesis.
\end{proof}

\subsection{Quadratic dependence of the cost}

We now realize each coordinate $g_i$ by potentials depending
\emph{quadratically} on the single parameter $c$. Denote the
functions of \eqref{eq:inverse} for this coordinate by
$a_i(N,c), A_i(N,c), f_i(M,c)$. For an integer $M$ large enough,
let
\[
        j_0(M)=\max\{j:D_j\le\sqrt M\},\qquad
        j_1(M)=\min\{j:D_j\ge10M\}.
\]
The following finite dependence is useful:
\begin{equation}\label{eq:prefix}
   f_i(M,c)\ \text{depends only on the first } j_0(M)
                              \ \text{bits of }c .
\end{equation}
Indeed this inverse value is in $[M,2M]$. If $R_l\le2M<R_{l+1}$,
knowledge through $Q_{l+1}$ suffices on this interval. That requires
$J=\sum_{n\le l+1} n^2\le(l+2)^3$ bits. The choice of $R_l$ gives
$D_J\le\sqrt{R_l/2}\le\sqrt M$. If $2M<R_1$, only $Q_1$ is needed.
All assertions hold for every $i$.

In each $U_k$ of \eqref{eq:scales}, with $M=M_k$, take all binary
strings $e$ of length $j_1(M)$ and denote their zero-tail
representatives in \eqref{eq:cantor} by $c_e$. Split $U_k$ into
$2^{j_1(M)}$ equal intervals $U_{k,e}$ in lexicographic order.
Since $D_{j_1-1}<10M$, the number of these intervals is at most
$2\log_2(10M)$, polynomial in $k$. Replace \eqref{eq:scalarbumps}
by the single common shift and the following family of costs:
\begin{equation}\label{eq:family}
 \begin{split}
 \theta(z)&=\sum_{k,e}2^{1-M_k}\phi_{U_{k,e}}(z),\\
 W_i(z,c)&=W_*(z)+
   \sum_{k,e}\left(2^{-2 f_i(M_k,c_e)}
                +2^{-M_k/2}(c-c_e)^2\right)\psi_{U_{k,e}}(z).
 \end{split}
\end{equation}
Each coefficient of this polynomial in $c$ is flat at zero and in
$\reg$ with uniform bounds in $i$, by \eqref{eq:absorb}. There is
no need to extend a function defined on $\mathcal C$ to the real
line. The expression in \eqref{eq:family} is nonnegative for every
real $c$, and for each $c$ it vanishes precisely at $z=0$.

\begin{prop}\label{prop:simultaneous}
For every $c\in\mathcal C$ and every $i$, the two hypotheses of
Section~\ref{sec:estimate} hold for \eqref{eq:family}, with
$A=A_i(\cdot,c)$.
\end{prop}
\begin{proof}
Suppose $\theta(z)>0$ in the interval indexed by $(k,e)$ with
$M=M_k$. When $M>N$ the desired upper bound on $\theta$ in (i)
is automatic. Otherwise, if $W_i(z,c)\le C\delta^{2-2\epsilon}$,
then $\psi_{U_{k,e}}=1$ there and
\[
      |c-c_e|\le\sqrt C\,2^{-(1-\epsilon)N+M/4}
                       <\tfrac12\,2^{-\sqrt M}
\]
for small fixed $\epsilon$ and large $N$. The first $j_0(M)$
bits must agree, so $f_i(M,c)=f_i(M,c_e)$ by \eqref{eq:prefix}.
The argument of Lemma~\ref{lem:weights} gives (i).

For (ii) choose $m=M_k$ just as in that lemma with $A_i(N,c)$.
Take $e$ equal to the first $j_1(m)$ bits of $c$. The omitted
tail is at most $2^{-10m}$ and \eqref{eq:prefix} applies. On
the middle third of this interval the extra cost is at most
$2^{-m/2-20m}=o(\delta^2)$. The interval still has length bounded
below by an inverse power of $N$. This proves (ii).
\end{proof}

\section{Disjoint bands on one torus}\label{sec:channels}

Use physical unit-torus coordinates $(q_1,q_2,z,t)$. We will
construct one drift $b$ and a polynomial family
\begin{equation}\label{eq:quad}
       V_c=V_0-2\gamma c+\kappa c^2,\qquad
           V_c\ge0\ (c\in\R),\qquad 0\le\kappa\le1/2 .
\end{equation}
All coefficients vanish to infinite order along
$E_0=\{z=0\}$. This set fixes the additive normalization.

\subsection{Gluing and a boundary inequality}

Fix $0<\tau\le1$. For $i\ge1$ put
\[
  z_i=2^{-i-1},\quad d_i=2^{-i-5},\quad
  Z_i=(z-z_i)/d_i,\quad s_i=\tau\exp(-\exp(1/d_i)).
\]
The open strips $|Z_i|<2$ are pairwise disjoint. In
$\Omega_i=\{|Z_i|<1\}$ place \eqref{eq:speed} at speed $s_i$,
with transverse coordinate $Z_i$ and coefficients
\eqref{eq:family}. Use the same first two spatial charts centered
at $(q_1,q_2)=(0,0)$ and the same phase $t$. Write $\Gamma_i$
for $(0,0,z_i,t)$ and $\mu_i$ for its uniform probability.
Denote by $b^{(i)}$ the resulting physical drift, defined also
for $|Z_i|<2$. It has zero $z$ component and zero divergence.
Multiplication by a function of $z$ preserves both properties.

Choose cutoffs in $\reg$ as follows, all between zero and one.
Let $\zeta(Z)$ equal one for $|Z|\le 3/2$ and be supported in
$|Z|<2$. Let $\lambda_0$ equal one near $|Z|=1$ and be supported
in $3/4<|Z|<5/4$. Let $\lambda_1$ equal one on $\supp\lambda_0$
and be supported in $1/2<|Z|<3/2$. Fix $M_0>C_5+2$, with $C_5$
as in Lemma~\ref{lem:central}, and choose
$D_0>1+4M_0^2\|\lambda_0'\|_\infty^2$. Define, in the $i$-th strip,
\begin{equation}\label{eq:glue}
 \begin{split}
 b&=\zeta(Z_i)b^{(i)},\\
 V_c&=(1-\zeta(Z_i))\,V_*(z)
        +\zeta(Z_i)s_i^2\big(W_i(Z_i,c)+\chi(t)P\big)
        +D_0s_i^2 d_i^{-2}\lambda_1(Z_i),
 \end{split}
\end{equation}
where $V_*(z)=\tau^2\omega_0(\sin^2(\pi z))$ with \eqref{eq:omega}.
Elsewhere set $b=0$, $V_c=V_*$. Formula \eqref{eq:quad} follows
from the individual nonnegative summands in \eqref{eq:family}
and their disjoint supports. In particular its homogeneous quadratic
extension $a^2 V_0-2ad\gamma+d^2\kappa$ is nonnegative for all
real $a,d$. The zero set of $V_c$ is independent of $c$.

All these data are in $\reg$. The scaled local coefficients have
uniform bounds before the $Z_i$ rescaling. This includes the drift
by composition with the common $\theta$. The losses $d_i^{-r-2}$
in order $r$ are absorbed by $s_i$ using \eqref{eq:absorb} with
$u=1/d_i$. For the term $\zeta(Z_i)V_*(z)$ note that $z$ is
comparable to $d_i$ on the strip. The analytic function
$1/\sin^4(\pi z)$ there varies by at most a small constant on a
complex disk of radius $c_1d_i^5$ about each real center, for
$c_1$ small. The Cauchy bound on derivatives of $V_*$ on the
strip is thus
\[
    r!(C d_i^{-5})^r\exp(-c_2\exp(c_3d_i^{-4})).
\]
Use the product rule and \eqref{eq:absorb} as before. In each
case fixed derivatives tend to zero at the accumulating slice.
The estimates apply to the individual polynomial coefficients.

Consider \eqref{eq:pde} for $V_c$ and \eqref{eq:matrices}. For
each fixed $i$ the function
\[
                        B_i(z)=M_0 s_i\lambda_0(Z_i)
\]
extended by zero is a subsolution for small $h$. Indeed
$b\cdot DB_i=0$. On its support the last summand of
\eqref{eq:glue} exceeds $|DB_i|_{\Aq}^2$ by at least $s_i^2 d_i^{-2}$.
This absorbs $h(B_i-\divv(\Jq DB_i))$ for sufficiently
small $h$ with $i$ fixed. Elsewhere the subsolution inequality
is immediate. By comparison $u_h\ge B_i$. Thus on
$\partial\Omega_i$ the value is at least $M_0s_i$. By
Lemma~\ref{lem:central}, for small $h$ the minimum in the band
is at most $(C_5+1)s_i$. This proves \eqref{eq:boundary} in
each band with $\gamma=s_i$. No common threshold in $h$ over
all bands is required.

\subsection{Values on the zero-cost orbits}

We display the parameter in the notation $u_{h,c}$ when needed.
The family is bounded and equi-Lipschitz for $0<h\le1$ and $c$
in any fixed compact interval, and
\begin{equation}\label{eq:reference}
                  u_{h,c}|_{E_0}\longrightarrow0
                       \quad\text{uniformly}.
\end{equation}
To see this, fix $q_*\in E_0$ and use \eqref{eq:stationary} in
all four variables with $J=|q-q_*|^4$ near the point. Since
$b,V_c$ are flat there, the expectation of the right-hand
integrand is $O(h^{3/2})$ using the sixth moments and
$B=-\Jq DJ$. By the gradient bound the value at $q_*$ differs
from its expectation by $O(h^{1/4})$. This proves pointwise
convergence uniformly on bounded parameter intervals, hence
\eqref{eq:reference} by equicontinuity, and boundedness on
the entire torus. The matrices are held fixed here.

Within each closed band the unique admissible probability is
$\mu_i$. Globally every admissible probability is a mixture of
these and a probability supported on $E_0$. Indeed the bands
are invariant because the transverse component vanishes, and
elsewhere the potential is positive except at $E_0$. The critical
value is zero, by testing with constants and evaluating any
test function at $E_0$ where the value of the Hamiltonian is $|Df|_\Aq^2$.

Put $N_h=\log_2(1/\sqrt h)$ and $w_i=\cd s_i$. In particular
$w_i>0$ and $w_i\to0$. Propositions~\ref{prop:simultaneous}
and \ref{prop:orbit} give, for each fixed $i$,
\begin{equation}\label{eq:coordinate}
       \sup_{\Gamma_i}|u_{h,c}-w_i g_i(N_h,c)|\to0
                                      \qquad(c\in\mathcal C).
\end{equation}
The convergence is uniform in $c\in\mathcal C$. We give the
details because they also govern perturbations of the cohomology
class. The central bound and the subsolution above are uniform
on compact parameter intervals for each fixed band, by the
common flatness estimates. In Proposition~\ref{prop:transfer}
one may take a subsequence $c_h\to c_0$. The potentials converge
uniformly and have the same zero set, so that every limiting
occupation measure on good paths in this band is still $\mu_i$.
The proof of \eqref{eq:lowercost} uses only uniform smooth bounds,
\eqref{eq:affordable} and fixed geometry. In particular the
Lipschitz constants of $\sqrt{W_i}$ are uniformly bounded. In
\eqref{eq:uppercost} the length and potential estimates on the
chosen intervals in Proposition~\ref{prop:simultaneous} are uniform
as well. The $o(N)$ overshoot is uniform because $A_i(N,c)$ lies
between $N/2$ and $N$ and the successive scale ratios tend to one.
Finally the proof of \eqref{eq:dpp} passes to the limit for
$c_h\to c_0$ using uniform convergence of the costs. This gives
the oscillation conclusion on $\Gamma_i$ and proves the asserted
uniformity.

For $c$ outside $\mathcal C$, one has instead
\begin{equation}\label{eq:outside}
                 \sup_{\Gamma_i}|u_{h,c}-w_i|\to0 .
\end{equation}
Indeed, for $c$ a positive distance from $\mathcal C$, an active
shift at any $M_k\le N$ costs at least
$\dist(c,\mathcal C)^2 2^{-N/2}$. This precludes such a shift
in hypothesis (i). Thus (i) holds with $A(N)=N$. For (ii) use
$m=\lceil N+\sqrt N\rceil$ and the interval $[-2/N,-1/N]$
in the model coordinate. There $\theta=0$,
$2^{1-m}\le\delta$ for large $N$ and $W_i=W_*=o(\delta^2)$. This proves
\eqref{eq:outside} locally uniformly off $\mathcal C$.
The same return argument on this negative interval gives
\begin{equation}\label{eq:allbox}
             0\le u_{h,c}|_{\Gamma_i}\le w_i+o(1)
\end{equation}
uniformly on any compact parameter interval, by the upper
bound alone in Proposition~\ref{prop:orbit}.

\section{An explicit family of critical solutions}\label{sec:profiles}

Define $d_c(q,E)$ as the infimum of
\[
        \int_0^T\left(V_c(\gamma)
                   +\tfrac14|\dot\gamma-b(\gamma)|_{\Aq(\gamma)^{-1}}^2\right)dr
\]
over $T>0$ and absolutely continuous paths from $q$ to $E$ in
time $T$. This quantity is finite and Lipschitz in $q$, uniformly
on bounded parameter intervals, by prepending a short segment
at unit speed. It is zero on $E$ by taking short constant paths.
For $v\in\mathcal Q$ put
\begin{equation}\label{eq:profile}
 U_c(v)(q)=\min\left\{ d_c(q,E_0),\
                   \inf_{i\ge1}\big(w_i v_i+d_c(q,\Gamma_i)\big)\right\},
       \quad d_w(v,v')=\sup_i w_i |v_i-v'_i|.
\end{equation}
The metric $d_w$ induces the compact product topology because
$w_i>0$ and $w_i\to0$. Formula \eqref{eq:profile} is nonexpanding
from this metric to the uniform norm.

\begin{thm}[Profiles and moving parameters]\label{thm:profiles}
For $c\in\mathcal C$ the map $U_c$ is an isometry of
$(\mathcal Q,d_w)$ into $C(\T^4)$, and
\begin{equation}\label{eq:tracking}
       \|u_{h,c}-U_c(g(N_h,c))\|_\infty\longrightarrow0
                       \quad \text{uniformly on }\mathcal C.
\end{equation}
For $c\notin\mathcal C$ there is convergence to $U_c(\mathbf 1)$,
where $\mathbf 1=(1,1,\ldots)$. At every $c_0\in\mathcal C$,
\begin{equation}\label{eq:joint}
      \left\{\lim_{n\to\infty}u_{h_n,c_n}:
                 h_n\downarrow0,\ c_n\to c_0\right\}
                         = U_{c_0}(\mathcal Q).
\end{equation}
All these statements hold with \eqref{eq:matrices} in
\eqref{eq:pde}, and for fixed $\Aq$ the profiles are independent
of $\Jq$.
\end{thm}
\begin{proof}
First suppose $c_n\to c_0$, $h_n\downarrow0$ and a uniform
limit $u$ exists. It obeys \eqref{eq:dpp} with $V_{c_0}$.
By \eqref{eq:reference}, \eqref{eq:allbox} and constancy on
the orbits, its values there are $0$ and $w_i v_i$ for some
$v\in\mathcal Q$. We claim $u=U_{c_0}(v)$. One inequality
$u\le U_{c_0}(v)$ follows by using paths to the indicated
sets. For the other, start at $q$ and follow minimizing
paths in \eqref{eq:dpp} for times tending to infinity. As
in Lemma~\ref{lem:trace}, subsequential occupation limits are
admissible. They are supported on the compact set
\[
                    \mathcal S=E_0\cup\bigcup_i\Gamma_i .
\]
Thus some intermediate points along those paths have distance
to $\mathcal S$ tending to zero. The initial portions are
minimizing in \eqref{eq:dpp}. Join their endpoints to the
nearest points in $\mathcal S$ at unit speed, adding $o(1)$
in action and changing the terminal value by $o(1)$. This
gives $U_{c_0}(v)(q)\le u(q)$.

Conversely, fix $c_0\in\mathcal C$ and $v\in\mathcal Q$.
For each $l$ keep the first $l-1$ blocks of the code for $c_0$,
take the $l$-th block to round $v$ to its allowed grid and tail,
and complete the code arbitrarily to $c_l\in\mathcal C$. Then
$c_l\to c_0$. With $h_l=2^{-2R_l}$,
$g(N_{h_l},c_l)\to v$. By \eqref{eq:coordinate} and compactness,
every subsequential limit has exactly the prescribed values, and
the preceding representation gives $u_{h_l,c_l}\to U_{c_0}(v)$.
This proves \eqref{eq:joint} and also shows that $U_{c_0}(v)$
has the exact trace $w_i v_i$ on each orbit. Hence the
nonexpanding inequality in \eqref{eq:profile} is an equality.

The map $(c,v)\mapsto U_c(v)$ is continuous on
$\mathcal C\times\mathcal Q$. To prove it, let
$(c_n,v^n)\to(c_0,v)$. By the realization just proved, approximate
each $U_{c_n}(v^n)$ within $1/n$ by a solution with viscosity
less than $1/n$ and parameter within $1/n$ of $c_n$.
Every limit of the approximants has the specified trace for
$v$, hence equals $U_{c_0}(v)$. Compactness proves continuity.
To obtain \eqref{eq:tracking}, pass along any sequence to limits
of $c$, $g(N_h,c)$ and $u_{h,c}$. Equation \eqref{eq:coordinate}
and the representation identify the last limit, and continuity
then proves the uniform assertion. Off $\mathcal C$, use
\eqref{eq:outside} in the same representation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Embed $K$ in $\mathcal Q$ and take $c\in\mathcal C$ from
Lemma~\ref{lem:continuum}. Use the drift and potential
\eqref{eq:glue} with this fixed $c$ and $\Aq=\Jq=I$. Since $N_h$
runs through all sufficiently large real numbers,
\eqref{eq:tracking} gives the cluster set $U_c(K)$, isometric
to the embedded $K$ for $d_w$. The critical value and the
normalization were proved in Section~\ref{sec:channels}.
\end{proof}

\begin{remark}
Even for a prescribed singleton of limits at $c_0$, the joint
limit set \eqref{eq:joint} is infinite dimensional. Moreover,
if the two matrices $\Jq$ and $\widetilde\Jq$ meet
\eqref{eq:matrices} with the same $\Aq$, the
two solution families differ by $o(1)$ in uniform norm at each
fixed $c$, uniformly for $c\in\mathcal C$, by \eqref{eq:tracking}
and \eqref{eq:outside}.
\end{remark}

\section{One geodesic Hamiltonian}\label{sec:metric}

We now fix a single metric. The parameter $\tau$ in
Section~\ref{sec:channels} allows us to do this in any prescribed
$C^\infty$ neighborhood of the standard flat metric. The drift
is $\tau$ times a fixed smooth field, and the polynomial coefficients
$V_0,\gamma,\kappa$ in \eqref{eq:quad} are $\tau^2$ times fixed
smooth functions. Put
\begin{equation}\label{eq:volume}
     D_0^{\,g}=(1-V_0-|b|^2/4)(1-\kappa)-\gamma^2,\qquad
                   \lambda=1/D_0^{\,g}.
\end{equation}
For $\tau$ small, $1/2\le D_0^{\,g}\le1$ by \eqref{eq:quad}.
Use $\Aq=\operatorname{diag}(1,1,\lambda,1)$ as in
\eqref{eq:matrices}. On $\T^4\times\T^2$ denote the covectors
by $(p,a,r)$ in the base and the $\xi,\eta$ directions. Define
\begin{equation}\label{eq:cometric}
 \boxed{\quad G(q,p,a,r)=|p|_\Aq^2-a b\cdot p+
        (1-V_0)a^2+2\gamma ar+(1-\kappa)r^2 .\quad}
\end{equation}
The coefficients are independent of $\xi,\eta$.

\begin{proof}[Proof of Theorem~\ref{thm:metric}]
Since $b_z=0$, the Schur complement of $\Aq$ in \eqref{eq:cometric}
is
\[
            \begin{pmatrix}
              1-V_0-|b|^2/4&\gamma\\
              \gamma&1-\kappa
            \end{pmatrix}.
\]
It is positive definite with determinant $D_0^{\,g}$. Thus $G$
is the squared cometric of a smooth Riemannian metric $g$. Its
matrix determinant is $\lambda D_0^{\,g}=1$, so $g$ has volume
density one. The metric tends to the standard flat metric in
$C^\infty$ as $\tau\to0$. The metric dual fields of $d\xi$ and
$d\eta$ have horizontal parts $-b/2$ and $0$, respectively,
and vertical parts independent of $\xi,\eta$. Their divergences
vanish by volume preservation of $b$. Both forms are therefore
closed and co-closed.

On the two-plane the zero test function gives
\[
   \alpha_G(a\,d\xi+r\,d\eta)
       \le a^2+r^2-\min_q\left(V_0 a^2-2\gamma ar+\kappa r^2\right)
       =a^2+r^2
\]
by \eqref{eq:quad} and vanishing at $E_0$. For the reverse
inequality, fix any base point in $E_0$, where $G$ is Euclidean,
and integrate $G(q,D_q f,a+f_\xi,r+f_\eta)$ over the vertical
two-torus. The vertical derivatives have mean zero. The average
is at least $a^2+r^2$.

At $(a,r)=(1,c)$ lift a base function $u$ independently of the
last two variables. Then
\[
   G(q,Du,1,c)-\alpha_G(d\xi+c\,d\eta)
                    =|Du|_\Aq^2-b\cdot Du-V_c,\qquad
   \Delta_g u=\divv(\Aq Du).
\]
The second identity follows from constant volume density and
vertical translation invariance. Consequently the lift of the
solution of \eqref{eq:pde} with $\Jq=\Aq$ solves
\eqref{eq:metric}. The flat Laplacian uses $\Jq=I$. Uniqueness
in both cases follows by comparison at extrema of differences.
By Theorem~\ref{thm:profiles} the two families differ by $o(1)$
in uniform norm for every fixed $c$. They even have the same
conclusion for any fixed convex combination of the two Laplacians,
since the resulting $\Jq$ satisfies \eqref{eq:matrices}.
Choose $c$ as in Lemma~\ref{lem:continuum} and apply
\eqref{eq:tracking}. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reg}]
The cutoffs, motions and sums of Section~\ref{sec:weights} lie
in $\reg$. The coefficient estimates in
Sections~\ref{sec:coding} and \ref{sec:channels} preserve this
property in the four-dimensional examples. Equations
\eqref{eq:volume} and \eqref{eq:cometric} and matrix inversion
in a compact subset of the positive definite matrices preserve
the same bounds. This gives the claimed regularity simultaneously
in every order $s>1$.
\end{proof}

\begin{cor}[An integral class in dimension five]\label{cor:five}
For each continuum $K$ there is a metric on $\T^5$ arbitrarily
$C^\infty$ close to flat, of volume density one, for which the
conclusion of Theorem~\ref{thm:metric} for $K$ holds at the fixed
integral class $d\xi$ with critical value one.
\end{cor}
\begin{proof}
Choose the code first, so that $V_c$ is fixed. Remove the last
cyclic variable and use
\[
 |p|_\Aq^2-a b\cdot p+(1-V_c)a^2,\qquad
                   \lambda=(1-V_c-|b|^2/4)^{-1}.
\]
The same determinant, harmonicity, averaging and reduction
arguments apply.
\end{proof}

\begin{cor}[Abundance inside the parameter set]\label{cor:generic}
In every nonempty relatively open subset of $\mathcal C$ the
metric of Theorem~\ref{thm:metric} realizes any given continuum
for uncountably many parameters. On a dense $G_\delta$ in
$\mathcal C$ the limit set is a Hilbert cube. On the open dense
complement of $\mathcal C$ in the real line the solutions converge.
\end{cor}
\begin{proof}
Any finite initial block of bits may be prescribed before coding
a continuum by Lemma~\ref{lem:continuum}. In each subsequent block
$l$ one may change its last coordinate arbitrarily, since the
resulting change in $d_{\mathcal Q}$ is at most $2^{-l}$.
This gives uncountably many choices. For each member of a countable
base of nonempty open sets of $\mathcal Q$, requiring $Q_l$ to
enter it for some $l\ge n$ is open and dense in $\mathcal C$,
for every $n$. Intersect these requirements. The cluster set of
$Q_l$ is now all of $\mathcal Q$, so the conclusion follows from
\eqref{eq:tracking}. Finally $\mathcal C$ is compact with empty
interior by \eqref{eq:cantor}. Apply \eqref{eq:outside} and
Theorem~\ref{thm:profiles}.
\end{proof}

\begin{cor}[Sampling the viscosity]
For the four-dimensional and metric realizations, fix the parameter and either of the two diffusion operators. The full cluster set persists along every strictly decreasing sequence $h_j\to0$ satisfying
\[
  \frac{\log(1/h_{j+1})}{\log(1/h_j)}\longrightarrow1 .
\]
In particular $h_j=1/j$ and $h_j=2^{-j}$ both suffice. The same sampling statement holds for the interval of slopes in Theorem~\ref{thm:spectral}.
\end{cor}
\begin{proof}
Put $N_j=\log_2(1/\sqrt{h_j})$. For $N_j\le N\le N_{j+1}$, every coordinate of the code differs from its value at $N_j$ by at most $\log(N_{j+1}/N_j)/8=o(1)$, uniformly in the coordinate. The induced change in \eqref{eq:profile} is at most this bound times $\sup_i w_i$. Apply \eqref{eq:tracking} at the two scales and use the lift for the metric case. Off the code set there is convergence anyway. For the slopes apply the scalar bound directly in \eqref{eq:rate}. Every limiting sequence can thus be replaced by sampled scales with vanishing error.
\end{proof}

\section{Scope of the examples}

The ability to prescribe \eqref{eq:rate} relies on a family of
secondary returns near the homoclinic trajectory. The shortest
affordable one is controlled from below by the total running cost,
and a particular plateau realizes the reverse bound. The condition
on the scale function in \eqref{eq:inverse} ensures that the
thresholds can be inverted without introducing a second limiting
operation.

The examples leave the real analytic case open. Their coefficients
are flat on the accumulating set of bands, and the freedom in
\eqref{eq:family} depends on that feature. The uniformly convex
four-dimensional examples use a nonzero drift. The Riemannian
examples use nonzero cohomology. For the unshifted geodesic
Hamiltonian the solution at class zero is identically zero.
The calculation of $\alpha_G$ is on the indicated plane and places
no regularity requirement on $\alpha_G$ in the other directions.

\enlargethispage{2\baselineskip}\smallhead{Contributions and verification}
Akram Younso directed the project and serves as contact. OpenAI Codex agents developed the proofs, wrote the manuscript and checked the arguments. The accompanying checks cover finite identities in the construction. The analytic proofs are written arguments.

\setlength{\parskip}{0pt}

\smallhead{Research support}
We welcome support from AI research laboratories for model access and computing time to extend this work and its formal verification.

\end{document}